\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[left=0.95in,right=0.95in,top=0.86in,bottom=0.88in,footskip=26pt]{geometry}
\usepackage{graphicx,caption}
\newcommand{\plate}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}
\centering\includegraphics[width=.97\linewidth]{figures/#1.pdf}
\captionof{figure}{#2}\label{#3}\end{minipage}\par\addvspace{4pt}}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Gibbs mass of protected energy classes in quadratic spin rings},pdfauthor={Mark Gladden - Astra models}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\one}{\mathbf 1}
\newcommand{\FF}{F_{\R}}
\newcommand{\G}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\title{Gibbs mass of protected energy classes\\ in quadratic spin rings}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\begin{flushleft}
\vspace*{-5pt}\textcolor{MidnightBlue}{\rule{31pt}{1.8pt}}\par\vspace{5pt}
{\LARGE\bfseries Gibbs mass of protected energy classes\\[1pt] in quadratic spin rings\par}
\vspace{8pt}{\normalsize Mark Gladden - Astra models\par}{\small EQP.ai research laboratory\par}
\end{flushleft}\vspace{-5pt}
\begin{abstract}
How much Gibbs mass can lie in a single conserved energy class? For an $N$-cell periodic quadratic spin chain with both flat and dispersive bands, we partition energies modulo the integer span of the flat frequencies. At every fixed finite positive inverse temperature $\beta$, the largest class has Gibbs weight $O(N^{-1/2})$ in the physical spin ensemble. This spectral bound does not assume any dynamics. If strictly interval-local jumps of an exactly Gibbs-stationary generator obey the compact-flat-mode restriction, the classes are protected even under unrestricted coherent control. Beyond the fixed-support threshold, two complementary unions then give stationary states of orthogonal support, each with excess free energy tending to $\beta^{-1}\log 2$. For a free three-orbital ring, an exact rank calculation for both boundary twists and a bound on parity conditioning sharpen the maximal weight to $\exp[-\Omega_\beta(\varphi(N))]$, where $\varphi$ is Euler's totient.
\end{abstract}
\section{What a count of sectors leaves open}
A Hamiltonian can have many conserved sectors while one of them carries nearly all its Gibbs mass. For $N\ge2$, take one weight $1-1/N$ and $N$ weights $1/N^2$. Any union has mass at most $1/N$ or at least $1-1/N$, regardless of how many sectors it contains. Thus counting sectors alone cannot guarantee two complementary unions of comparable mass.

We consider a ring whose Jordan--Wigner spectrum has both constant and nonconstant bands. The conserved label is the many-body energy up to an integer combination of the constant frequencies. How much Gibbs weight can a single value of that label carry? Flat energies can be incommensurate: their integer span can be dense, so a lower bound on the spacing between labels would be the wrong hypothesis.

The locality premise in Section~\ref{s:inputs} protects the energy-residue partition: even the coherent term must preserve it. A count of classes on prime rings is background only; our weight proof does not use it. For its weights we pass to a coarser vector-space quotient, where a subset-sum bound applies to the dispersive occupations. We estimate each boundary twist after projection to its physical parity. In the example the two quotient ranks can differ even on the same ring. One rank suffices to count classes; our weight bound uses both.

\plate{class-masses}{Counting classes versus dividing their weight. Top: in the opening example with $N=4$, the four small classes each have mass $1/16$. Bottom: in a three-block stationary control, one block carries $3/7$ and its complement $4/7$. The dotted line marks half of the total mass; neither strip is a spin-ring measurement.}{fig:split}

\newpage
\section{Physical spin rings and the locality input}\label{s:inputs}
Fix a periodic finite-range quadratic Hamiltonian on a line with $p$ physical spin sites per cell. More precisely, the local spin terms are Jordan--Wigner images of even quadratic Majorana terms. The $N$-cell Hamiltonian $H_N$ periodizes those \emph{spin} terms, including terms crossing the seam. Its infinite one-particle symbol is a Hermitian Laurent matrix on the unit circle,
\[
 K(z)=i\sum_{|j|\le h} A_j z^j,\qquad A_j\in M_{2p}(\R),\quad A_{-j}^{\mathsf T}=-A_j .
\]
The coefficients and the cell are fixed as $N$ varies. At least one energy band is constant and the multiset of eigenvalues of $K(z)$ varies with $z$. Set $n=pN$. The two physical spin blocks are selected parities of auxiliary Fock Hamiltonians on the grids $z^N=\tau$, $\tau\in\{+1,-1\}$. After diagonalization their energies are
\begin{equation}
 E_{\mathrm{vac},\tau}+\sum_{j=1}^n \epsilon_{j,\tau}x_j,\qquad
 x_j\in\{0,1\},\quad \sum_j x_j\equiv\eta_\tau\pmod 2 ,
 \label{eq:fock}
\end{equation}
where $0\le\epsilon_{j,\tau}\le E$ for a constant $E>0$. The vacuum energy and the parity $\eta_\tau$ may depend on the block. For the parity-resolved trace identities in the finite XY chain, see Bia\l{}o\'nczyk, G\'omez-Ruiz and del Campo \cite[Prop.~2.5]{bgd}. Let $\G\subset\R$ be the additive group generated over $\Z$ by the flat one-particle energies. In the \emph{full physical} spectrum let $Q_c$ project onto the energies belonging to a single coset $c$ of $\G$. Keep only the nonempty classes. At $0<\beta<\infty$ write $\rho=e^{-\beta H_N}/\Tr e^{-\beta H_N}$ and $w_c=\Tr(\rho Q_c)$. The projectors are not required to be local.

\paragraph{Inherited local-noise premise.}
We use the mixed-band local-noise restriction as an input, not as a conclusion of the thermal estimates. Its needed form is the following. Fix a support bound $R$ in consecutive physical spin sites. Beyond a possibly ineffective threshold depending on $H,\beta,R$, consider any representation
\[
 \LL(B)=-i[V,B]+\sum_\alpha
 (J_\alpha BJ_\alpha^*-\tfrac12\{J_\alpha^*J_\alpha,B\}),\qquad \LL(\rho)=0 ,
\]
with each $J_\alpha$ supported on an interval $S_\alpha$ of at most $R$ sites. The premise requires that after periodization each original jump lies in the even Clifford algebra generated by flat one-particle vectors supported in its own $S_\alpha$. We do not derive that restriction here. The implication used below is that its Bohr frequencies, the differences of energies it connects, belong to $\G$: decompose a flat field into its components of definite Bohr frequency; these have frequencies equal to signed flat energies. Products add frequencies, and linear combinations introduce no others. No stationarity of the individual summands, reversibility, Gaussian form of the jumps, or bound on the Hermitian $V$ is imposed. This is a necessary restriction, not a sufficient condition for stationarity.

\paragraph{Why coherent compensation cannot connect classes.}
The jumps commute with $Q_c$ by their frequency restriction. The dissipative drift at $\rho$ is therefore block diagonal. Between energy eigenvectors $a,b$ in different classes stationarity says $V_{ab}(e^{-\beta E_b}-e^{-\beta E_a})=0$. Since $E_a\ne E_b$, we get $V_{ab}=0$. This is the strong-symmetry mechanism for stationary blocks \cite{bp}. The off-diagonal step is the unequal-eigenvalue condition of Sauer, Gneiting and Buchleitner \cite[Eqs.~(19)--(20)]{sgb}. Thus every $Q_c$ commutes with $V$ and all jumps and their adjoints. For any union $A$ of classes, $\LL(Q_A\rho)=Q_A\LL(\rho)=0$. Nothing forces $[V,H_N]=0$ inside a class, or makes a class irreducible.

\newpage
\section{Dispersive occupations in a vector quotient}\label{s:quot}
We recall the field-count input in the form needed for weights. Let $F_0\subset\mathbb C$ be finitely generated over $\Q$ and contain the coefficients of $K$ and all flat energies. Write $\FF=F_0\cap\R$. The containment $\G\subset\FF$ lets us enlarge a class to a coset of $\FF$. Here the quotients are additive: $\R/\G$ can have torsion, whereas $\R/\FF$ is a vector space over $\Q$.

Choose a nonconstant Laurent coefficient $c(z)$ of the characteristic polynomial in its spectral variable. Such a coefficient exists because the multiset of energies is not constant. Choose $h_c\ge1$ with all Laurent exponents of $c$ in $[-h_c,h_c]$. For a transcendence basis $T$ of $F_0/\Q$ let $e=[F_0:\Q(T)]$. With $\varphi$ Euler's totient define
\begin{equation}
 C=2h_c e,\qquad E_C=\sum_{\varphi(q)\le C}\varphi(q),\qquad
 m_N=\left\lceil\frac{(N-E_C)_+}{2}\right\rceil .
 \label{eq:m}
\end{equation}
The degree estimate can be seen directly. A root of unity $z$ of order $q$ has degree $\varphi(q)$ over the purely transcendental field $\Q(T)$, so $[F_0(z):F_0]\ge\varphi(q)/e$ by the tower law. If $c(z)\in F_0$, then $z$ solves the nonzero polynomial $X^{h_c}(c(X)-c(z))$ over $F_0$ of degree at most $2h_c$. Thus $\varphi(q)>C$ forces $c(z)\notin F_0$ and hence at least one eigenvalue of $K(z)$ outside $F_0$. The exceptional set contains at most $E_C$ roots (finite, since $\varphi(q)\to\infty$). This is an arithmetic count, not an estimate on the locality threshold.

Each grid has $N$ distinct roots. The \emph{whole} twisted Majorana spectrum pairs as $\pm\epsilon_{j,\tau}$, so on each grid at least $m_N$ canonical energies have nonzero image in $\R/\FF$. We did not pair eigenvalues at a single momentum. The nonzero images need not be independent.

\begin{lemma}[A biased subset sum]\label{lem:bern}
Let $v_1,\ldots,v_m$ be nonzero vectors in a rational vector space and let independent Bernoulli variables $X_j$ have success probabilities in $[\nu,1-\nu]$, where $0<\nu\le1/2$. Put $b_j=2^{-j}\binom{j}{\lfloor j/2\rfloor}$. For $J\sim\mathrm{Bin}(m,2\nu)$,
\[
 \sup_u \Prob\!\left(\sum_{j=1}^m v_jX_j=u\right)
 \le B_m(\nu):=\E b_J\le [2\nu(m+1)]^{-1/2}.
\]
\end{lemma}
\begin{proof}
On the finite span choose a rational linear functional nonzero on each $v_j$ by avoiding finitely many proper hyperplanes. Its value event contains the vector event. Complement variables with negative coefficients, absorbing the constant shift. For a bias $p$ use a fair coin with probability $2\nu$ and otherwise a coin of bias $(p-\nu)/(1-2\nu)$, independently across coordinates. At $\nu=1/2$ use only fair coins. Given the fair positions and all other outcomes, subsets yielding a fixed sum form an antichain: every strict inclusion raises the sum. A uniformly random maximal chain visits at most one of its subsets and visits any particular $k$-set with probability $1/\binom{J}{k}$. Hence the fair conditional mass is at most $b_J$. Averaging gives the first bound.

The last estimate follows from $b_j^2\le 1/(j+1)$. For even $j$ use $b_{2k+2}/b_{2k}=(2k+1)/(2k+2)$ and $(2k+1)(2k+3)<(2k+2)^2$; odd indices follow from $b_{2k+1}/b_{2k}=(2k+1)/(2k+2)$. Cauchy--Schwarz gives $B_m^2\le\E[1/(J+1)]=[1-(1-2\nu)^{m+1}]/[2\nu(m+1)]$, by integrating $\E[x^J]$ on $[0,1]$.
\end{proof}
The finite comparison $B_m(\nu)$ also follows from Ju\v{s}kevi\v{c}ius's interval concentration theorem after scalar projection and rescaling \cite[Thm.~1.2]{jus}. Long and Ploscaru use the fair-coordinate argument for biases in $[0.1,0.9]$ \cite[Thm.~2.3]{lp}; the product-measure antichain bounds of Yehuda and Yehudayoff give the inverse-square-root rate for unequal biases \cite[Thms.~1, 4]{yy}.

\newpage
\section{Largest mass and balanced stationary restrictions}
\begin{theorem}[Mass on a physical ring]\label{thm:mass}
Under the spectral assumptions of Sections~\ref{s:inputs}--\ref{s:quot}, let $\nu=(1+e^{\beta E})^{-1}$ and $t=1-2\nu$. Every nonempty energy class satisfies
\begin{equation}
 w_c\le \delta_N:=\min\!\left\{1,\frac{2B_{m_N}(\nu)}{1-t^{pN}}\right\}
 \le \min\!\left\{1,\frac{2}{(1-t^{pN})\sqrt{2\nu(m_N+1)}}\right\}.
 \label{eq:mass}
\end{equation}
In particular $\max_c w_c=O_{H,\beta}(N^{-1/2})$. Under the local-noise premise, beyond its fixed-$R$ threshold these are masses of universally protected classes.
\end{theorem}
\begin{proof}
In one auxiliary Fock space the occupation probabilities before projection are independent with $p_j=(1+e^{\beta\epsilon_{j,\tau}})^{-1}$. Let $\mathcal P_\tau$ denote the required parity event in \eqref{eq:fock}. Its probability is
\[
 \Prob(\mathcal P_\tau)=\tfrac12\left(1+(-1)^{\eta_\tau}\prod_{j=1}^n(1-2p_j)\right)
 \ge\tfrac12(1-t^n).
\]
For a fixed class in the full spectrum, its occurrence in this block implies a prescribed affine sum modulo $\FF$, with $E_{\mathrm{vac},\tau}$ absorbed in the target. Select $m_N$ occupations having nonzero images in $\R/\FF$ and fix all the other occupations. Lemma~\ref{lem:bern} bounds the conditional probability of that sum by $B_{m_N}(\nu)$ and therefore gives the same unconditioned bound. Intersecting the event with $\mathcal P_\tau$ and dividing by $\Prob(\mathcal P_\tau)$ yields \eqref{eq:mass} in the physical block. The full state is the mixture of the two parity-projected blocks with their actual partition weights. A bound valid in both passes to that mixture. No occupation independence is asserted after projection. Since $E_C$ is fixed and $t<1$, the displayed rate follows.
\end{proof}
\begin{corollary}[Two comparable stationary alternatives]\label{cor:balance}
Let $\delta<1$ bound $\max_c w_c$. There is a union of classes $A$ of mass $a$ satisfying $|a-1/2|\le\delta/2$. Under the protection premise, the normalized restrictions $\sigma_A$ and $\sigma_{A^c}$ of $\rho$ are stationary for every admissible generator, and
\begin{gather*}
 \|\sigma_A-\sigma_{A^c}\|_1=2,\qquad
 \min_{S=A,A^c}\|\sigma_S-\rho\|_1\ge1-\delta,\\
 F_\beta(\sigma_S)-F_\beta(\rho)=\beta^{-1}\log(1/w(S))
 \le \beta^{-1}\log[2/(1-\delta)].
\end{gather*}
Here $F_\beta(\omega)=\Tr(\omega H_N)+\beta^{-1}\Tr(\omega\log\omega)$ and $\|\cdot\|_1$ is the trace norm without a factor of one half. The label entropy is at least $-\log\delta$, and its inverse participation number is at least $1/\delta$.
\end{corollary}
\begin{proof}
Add masses in any order. The consecutive partial sums bracketing $1/2$ differ by at most $\delta$. The closer one is within $\delta/2$ of $1/2$. Both sides are nonempty. With $w(S)=\Tr(Q_S\rho)$ and $\sigma_S=Q_S\rho/w(S)$, write $\rho=a\sigma_A+(1-a)\sigma_{A^c}$ with orthogonal supports. The distances from $\rho$ are exactly $2(1-a)$ and $2a$. On each support $\rho=w(S)\sigma_S$, hence $D(\sigma_S\|\rho)=-\log w(S)$ and the Gibbs free-energy identity gives the claim. Finally, $\sum_c w_c(-\log w_c)\ge-\log\delta$ and $\sum_c w_c^2\le\delta\sum_c w_c=\delta$. Stationarity follows from Section~\ref{s:inputs}.
\end{proof}

\section{The two twist ranks in a three-orbital ring}\label{s:rank}
Consider the number-conserving Hamiltonian with one-particle symbol
\begin{equation}
 h(z)=U\operatorname{diag}(3+z+z^{-1},1,\sqrt{2})U^{\mathsf T},
 \quad U=I-\tfrac17 vv^{\mathsf T},\quad v=(1,2,3)^{\mathsf T}.
 \label{eq:model}
\end{equation}
\newpage
The $N$-cell chain has $3N$ spins. Periodizing the Jordan--Wigner strings for onsite and adjacent-cell hoppings gives terms on at most six consecutive sites. Since $v^{\mathsf T}v=14$, $U$ is orthogonal; its onsite rotation preserves total parity and separates one dispersive channel from two flat ones. Across the seam, the spin hopping is $-P$ times the fermion boundary hopping in the untwisted ordering: $P=\prod_j Z_j$ supplies the missing string, and its endpoint factors exchange the two transverse Pauli products with a minus sign. In the eigenspace of the spin parity operator $P$ with eigenvalue $\pi\in\{+1,-1\}$ the twist is $\tau=-\pi$. Before parity projection, the twist has dispersive energies $3+z+z^{-1}$ for $z^N=\tau$ and $N$ copies each of $1$ and $\sqrt2$.

Now $\G=\Z+\sqrt2\Z$ is dense. Set $F=\Q(\sqrt2)$. Let $r_\tau$ be the rational rank of the dispersive energies in $\R/F$ on twist $\tau$. The common additive constant 3 has zero image. Cyclotomic arguments also underlie the prime-size independence test for local free fermions in \cite[Property~1]{rb}; here we need only the ranks modulo $F$, for two specified twists at every size. At $N=8$, the periodic grid has rank zero, while the antiperiodic grid has rank two.

\begin{theorem}[Exact ranks]\label{thm:ranks}
For $N\ge3$ put $d_N=\varphi(N)/2$. Then
\[
 r_+=d_N-1-\one_{8\mid N},\qquad
 r_-=\begin{cases}
       d_N-1,&N\text{ odd},\\
       d_N-\one_{N\equiv4\ (8)},&N\text{ even}.
      \end{cases}
\]
In particular $r_+\le r_-$. At least $2^{r_-}$ different full physical energy classes modulo $\G$ occur.
\end{theorem}
\begin{proof}
Write $\zeta_m=e^{2\pi i/m}$ and $L=\Q(\zeta_N)$. The periodic traces $z+z^{-1}$ span $L^+$, its real subfield of degree $d_N$: powers of $\zeta_N$ span $L$ and $u\mapsto u+\bar u$ maps onto $L^+$. For odd $N$ the other grid consists of the negatives of these roots, so the trace spans agree.

For even $N$ let $K=\Q(\zeta_{2N})$. The nonidentity automorphism $\sigma$ of $K/L$ sends $\zeta_{2N}$ to its negative. Odd powers of $\zeta_{2N}$ span the minus eigenspace $\zeta_{2N}L$. Conjugation commutes with $\sigma$. Taking real traces therefore gives all of the minus eigenspace $W$ in $K^+$, and the fixed subspace there is $L^+$. Hence $\dim_\Q W=\varphi(2N)/2-\varphi(N)/2=d_N$. In particular $1\notin W$.

For the intersection calculation, $\sqrt2\in\Q(\zeta_m)$ precisely for $8\mid m$. Sufficiency uses $\sqrt2=\zeta_8+\zeta_8^{-1}$. Otherwise choose $a\equiv1\pmod m$ and $a\equiv3\pmod8$ if $4\nmid m$, or $a\equiv5\pmod8$ if $m\equiv4\pmod8$. These congruences agree modulo $\gcd(m,8)$ and give a unit modulo $\operatorname{lcm}(m,8)$. Its power automorphism fixes $\zeta_m$ and negates $\sqrt2$.

Consequently $L^+\cap F$ has dimension $1+\one_{8\mid N}$. For even $N$, $\sqrt2\notin K$ unless $4\mid N$. When $4\mid N$, $\zeta_8=\zeta_{2N}^{N/4}$, so $\sigma(\sqrt2)=(-1)^{N/4}\sqrt2$. The only possible nonzero intersection of $W$ with $F$ is therefore $\Q\sqrt2$ for $N\equiv4\pmod8$. Subtracting the intersection dimensions proves both ranks. For the count, vary the independent bits on the better grid. Fix all remaining bits except one designated flat bit. For each dispersive pattern set that bit to restore parity; its energy shift lies in $\G\subset F$ and preserves both labels. The $2^{r_-}$ subset sums are distinct modulo $F$, hence also modulo $\G$.
\end{proof}

\plate{twist-ranks}{The two ranks in Theorem~\ref{thm:ranks} for $3\le N\le20$, computed by exact cyclotomic arithmetic. Concentric marks denote equal ranks. At $N=8$, four classes are guaranteed by $r_-=2$, but $r_+=0$ gives no weight improvement in \eqref{eq:explicit}.}{fig:rank}

\newpage
\section{A parity reservoir for individual weights}\label{s:res}
The count in Theorem~\ref{thm:ranks} can use whichever grid gives more independent coordinates. To bound the full Gibbs state without estimating the relative weights of the twists, we also control the less favorable grid. Choosing a flat bit to restore parity now incurs a probability cost.

\begin{theorem}[Three-orbital thermal weights]\label{thm:explicit}
In \eqref{eq:model} set
\begin{align*}
 \nu_\beta&=(1+e^{5\beta})^{-1},\qquad
 a_\beta=\tanh(\beta/2)\tanh(\sqrt2\beta/2),\\
 \kappa_\beta&=a_\beta\tanh(5\beta/2),\qquad C_N(\beta)=(1+a_\beta^N)/(1-\kappa_\beta^N).
\end{align*}
For all $N\ge3$ the full physical masses satisfy
\begin{equation}
 \max_c w_c\ \le\ \Delta_N:=\min\{1,\ C_N(\beta)(1-\nu_\beta)^{r_+}\}.
 \label{eq:explicit}
\end{equation}
The count and the weights are spectral statements. Their universal stationarity interpretation uses the same eventual locality premise as before.
\end{theorem}
\begin{proof}
In one unprojected twist let $X$ be the dispersive and $Y$ the flat occupation vector. For an event $A$ depending only on $X$, put $b=\E(-1)^{|Y|}$, $d=\E(-1)^{|X|}$ and $s=(-1)^{\eta_\tau}$. The required parity event $\mathcal P_\tau$ has indicator $(1+s(-1)^{|X|+|Y|})/2$. Independence of $X$ and $Y$ gives
\[
 \Prob(A\mid\mathcal P_\tau)=\frac{\Prob(A)+s b\,\E[\one_A(-1)^{|X|}]}{1+sbd}
 \le\Prob(A)\frac{1+|b|}{1-|bd|}.
\]
The flat occupations have $b=a_\beta^N$. The $N$ dispersive energies lie in $[1,5]$, so $|bd|\le\kappa_\beta^N$.

Within each twist, varying $Y$ changes the energy by an element of $\G$, so even the original class event depends only on $X$ before parity projection. Enlarge it to the affine $F$-class event $A$ to use linear independence in $\R/F$. Choose $r_\tau$ independent dispersive images. Condition on the other dispersive bits. At most one selected bit pattern realizes $A$ because two such patterns would give a rational relation. Its probability is at most $(1-\nu_\beta)^{r_\tau}$. Apply the preceding parity bound and use $r_\tau\ge r_+$. Mixing the two projected physical blocks proves \eqref{eq:explicit}.
\end{proof}
The prefactor tends to one at fixed $\beta$, but parity conditioning cannot generally be dropped at finite size. A fair labelled bit and an independent unlabelled bit of bias $1/10$ illustrate the point: conditional on even parity the more likely label has probability $9/10$. Conversely, the $N^{-1/2}$ scale of the general subset-sum argument cannot be improved to an exponential using nonzero images alone: $m$ equal images with fair biases yield largest atom $b_m$.

\plate{parity-projection}{The two-bit control. The labelled bit $X$ is fair, while the spectator $Y$ has success probability $1/10$. Even parity retains only the diagonal entries at left. Renormalizing them gives $9/10$ and $1/10$, not the original equal weights.}{fig:parity}

Since $r_+=\varphi(N)/2-O(1)$, \eqref{eq:explicit} is at most $\exp[-\Omega_\beta(\varphi(N))]$. Since $r_-\ge r_+$, there are at least $\exp[\Omega(\varphi(N))]$ classes. The classical lower bound $\varphi(N)\gg N/\log\log N$ for large $N$ \cite[Thm.~15]{rs} gives these orders with $N/\log\log N$ on all rings and with $N$ itself on primes or powers of two. Corollary~\ref{cor:balance} applies with $\delta=\Delta_N$ whenever $\Delta_N<1$. In particular $-\log\Delta_N$ bounds the entropy of the class label from below; it is not the entropy of a stationary state within one class.

\newpage
\section{Interpretation and limits}
The two complementary supports carry Gibbs weights tending to one half. Under the locality premise, their normalized stationary restrictions each have excess free energy tending to $\beta^{-1}\log 2$. No lower bound on energy spacings is needed. The labels distinguish exact congruences, however, and reading one may require arbitrarily precise global measurements.

Small Gibbs components are known in other settings. Placke et al.\ bound the mass of a typical component for confined quantum codes at low temperature \cite[Thm.~S\,V.1]{prbk}. Their classical expander-code work bounds the mass of each component in its low-temperature decomposition \cite[Sec.~IV.2]{psbrk}. Those components are associated with energy barriers and long-lived states. Here the labels are exact energy congruences on a quadratic spin ring: the bound holds for every class at each fixed $0<\beta<\infty$, and exact stationarity is conditional on the stated jump restriction. Neither thermal fragmentation nor the entropy estimate from the largest mass is new. Likewise Lemma~\ref{lem:bern} is an elementary application of Littlewood--Offord theory; Ju\v{s}kevi\v{c}ius and Kurauskas give a sharper extremal comparison for an even number of summands \cite[Thm.~1]{jk}.

In the three-orbital example the onsite mixing of flat and dispersive orbitals follows the construction of Flach et al.\ \cite{flach}. The two cosine grids are the signed-cycle spectra of Mathai and Zaslavsky \cite[Thm.~2]{mz}; Berger's quadratic-field criterion \cite[Lem.~2.6]{berger} determines when $\sqrt2$ belongs to the cyclotomic field. What matters here is the rank left on each grid after quotienting by $\Q(\sqrt2)$.

Meckes \cite[Sec.~4]{meckes} uses cyclotomic degree to bound the probability that a random sign polynomial vanishes at a root of unity. Conditioning on the nonpivot coordinates is also the argument of the weighted Odlyzko lemma \cite[Lem.~4.3]{tv}. Our event is different: a many-body energy lies in a specified coset of the integer span of the flat energies. Its Gibbs weight includes both boundary twists, each projected onto its physical parity.

The dynamical conclusion is for exact stationarity and jumps of exactly bounded interval support, fixed before $N\to\infty$. It says nothing about tails or approximate stationarity. At $\beta=0$ even onsite depolarization fixes the target without protecting these classes; the weight bounds are not uniform as $\beta\to\infty$. The example is free after an onsite orbital rotation. No interacting robustness, local readout, efficient preparation, protected coherence or mixing time follows.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}